\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdftitle={Exact Tensor Cores of Elementary Abelian Two-Groups via the BGG Free-Interior Theorem},pdfauthor={Skander Jeddi},pdfsubject={Modular representation theory},pdfkeywords={BGG correspondence, Benson-Symonds invariant, tensor cores, constant Jordan type}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\reg}{\operatorname{reg}}

\title[Exact Tensor Cores via BGG]{Exact Tensor Cores of Elementary Abelian Two-Groups via the BGG Free-Interior Theorem}
\author{Skander Jeddi}
\date{1 January 2027}
\subjclass[2020]{20C20, 20C05, 14F05, 16E05}
\keywords{Benson--Symonds invariant, tensor powers, BGG, constant Jordan type, projective summand}
\begin{document}
\begin{abstract}
Let \(A=\F[C_2^k]\) in characteristic two. We use a BGG edge differential to split free summands in a graded \(A\)-module whenever its geometric rank-one homology vanishes in a range. This gives exact core dimensions for heterogeneous tensor products of truncated radicals and equal-kernels modules, closed finite tensor-power sequences, and exact mixed core formulas in terms of vector-bundle cohomology. A parity conjugacy identifies the primitive and group coproducts on a class of multigraded modules. We also obtain polynomial-times-exponential bounds for primitive constant-Jordan-type modules and compatibly graded group modules.
\end{abstract}
\maketitle
\tableofcontents

\section{Conventions and scope}
Let \(\F\) be algebraically closed of characteristic two (one may first extend scalars to the algebraic closure: all the ranks and free multiplicities below are unchanged). Put
\[
 A=\F[x_1,\ldots,x_k]/(x_1^2,\ldots,x_k^2),\quad
 J=(x_1,\ldots,x_k),\ z=x_1\cdots x_k,\ k\ge1.
\]
The group interpretation is \(x_i=g_i-1\) for a basis of \(C_2^k\). We distinguish the primitive tensor operators \(L_i=\sum_v x_i^{(v)}\) from the ordinary group tensor operators
\[
 T_i=\prod_v(1+x_i^{(v)})-1.
\]
The distinction is essential and has been studied by Benson and Carlson \cite[Sections 3--4]{BC}; see also the explicit warning in \cite[Warning 7.6]{BS}. For a module \(M\) put \(c(M)=\dim\core(M)\), where the core is the nonprojective summand, unique up to isomorphism by Krull--Schmidt. Since \(A\) is local, projective and free coincide. Define \(c_n(M)=c(M^{\otimes n})\) using the indicated coproduct. Submultiplicativity of core dimensions follows because free modules tensor any module to another free module for either Hopf structure. Thus \(\gamma(M)=\lim_{n\to\infty}c_n(M)^{1/n}\), with the usual zero convention, is the invariant of Benson--Symonds \cite{BS}.

For each nonzero geometric direction \(\lambda=\sum_i a_i x_i\), write \(H(M,\lambda)=\ker\lambda/\im\lambda\). A graded module has \(H_j(M,\lambda)=\ker(\lambda:M_j\to M_{j+1})/\lambda M_{j-1}\). Constant Jordan type (CJT) for the displayed linear directions in characteristic two means the dimension of this homology is constant on the full geometric projective space; checking only rational points of a finite field is not sufficient. In general characteristic, geometric CJT refers to all geometric \(\pi\)-points, not merely cyclic subgroup restrictions.

This paper develops finite sequences and mixed-product formulas, not only the growth invariant. BGG, rank varieties, equal-kernels theory and the CJT bundles are classical \cite{EFS,CFP,BP,Worch}. Our use of the BGG edge differential as a norm certificate and the truncated Betti/cohomology formula applies this classical machinery to exact tensor cores; the relationship of Betti numbers to sheaf cohomology itself is classical \cite{EFS}. The independent results end in Section~8. Appendix~\ref{app:conditional} records only a conditional comparison relying on the species formula claimed in the preprints of Wong \cite{Wong} and Coulembier--Flake \cite{CF}.

\section{Norm splitting and the BGG free interior}
\begin{lemma}[Norm certificate]\label{lem:norm}
For any finite-dimensional module \(M\),
\[
 c(M)=\dim M-2^k\rank(z:M\to M).
\]
For graded modules a maximal free summand may be chosen graded.
\end{lemma}
\begin{proof}
Lift a basis of \(zM\) to vectors \(v_1,\dots,v_r\). The map \(A^r\to M\) taking the basis to the \(v_i\) is injective: a nonzero kernel meets the socle \(zA^r\), whose images are independent. The algebra is Frobenius, by the nondegenerate pairing given by the coefficient of \(z\) in a product, hence the injection splits. The residual module has zero norm and therefore has no free summand. In the graded case take homogeneous lifts and take the degree-zero part of a retraction.
\end{proof}
Write \(\PP=\PP^{k-1}\), with homogeneous coordinates \(X_i\). For a finite-dimensional graded module \(M\), its BGG complex is
\[
 C(M)^i=M_i\otimes\cO(i),\qquad d=\sum_i X_i x_i.
\]
The exterior-algebra BGG construction is standard \cite{EFS}; here the algebra is the exterior algebra in characteristic two.
\begin{theorem}[BGG Free-Interior Theorem]\label{thm:bgg}
Assume \(H_j(M,\lambda)=0\) for every nonzero geometric \(\lambda\) and \(j<S\). Then \(M\) splits graded free summands with a complement vanishing in all grades \(j\le S-k\).
If \(M\) is supported at degrees at most \(T\) and \(S=T\), this is a maximal free summand. Its generator multiplicities in degree \(j\le T-k\) are the coefficients of
\[
 H_M(u)/(1+u)^k,\qquad H_M(u)=\sum_i(\dim M_i)u^i.
\]
Here the Hilbert series can be Laurent-polynomial; expand $(1+u)^{-k}$ in nonnegative powers of $u$.
\end{theorem}
\begin{proof}
For \(k=1\) split Jordan blocks; all nonfree blocks are homology, so the assertion follows directly. Assume \(k\ge2\). Since the complex is bounded below, exactness on each fibre below \(S\), starting at the bottom, makes the differential ranks locally constant in that range and gives sheaf exactness there.

Fix \(j\le S-k\) and twist \(C(M)\) by \(\cO(-j-k)\). In the hypercohomology spectral sequence obtained by taking line bundle cohomology first, the only rows are \(q=0,k-1\). The upper row is supported on \(i\le j\), the lower on \(i\ge j+k\). The upper edge term on page two is
\[
 E_2^{j,k-1}=M_j/JM_{j-1};
\]
Preceding Čech basis denominators are \(X_i(X_1\cdots X_k)\). The lower edge is\[E_2^{j+k,0}=\bigcap_i\ker(x_i:M_{j+k}\to M_{j+k+1}).\]
The only possible differential out of the upper edge after page two is \(d_k\). It equals multiplication by \(z\), up to a sign irrelevant here. Indeed the class \(v/(X_1\cdots X_k)\) represents \(v\) on the full intersection; in the Čech zigzag the cochain for a set \(I\) of removed indices is
\[
 x_Iv/\prod_{a\notin I}X_a.
\]
The Čech coboundary of the cochains at the next stage is the BGG differential of the preceding stage (terms with repeated \(x_i\) vanish). On the last stage the differential is the constant class \(zv\) on each chart. This also shows that the map descends through \(JM_{j-1}\).

The upper edge has total degree \(j+k-1<S\); hypercohomology there is zero because the sheaf cohomology complex vanishes below \(S\) and sheaf-cohomology degrees are nonnegative. Hence \(d_k\) is injective. For every \(j\le S-k\), lift a basis of \(M_j/JM_{j-1}\) homogeneously. Its norm images are independent in degree \(j+k\); together over all such \(j\) the images are independent by grading. Lemma~\ref{lem:norm}'s argument splits the entire free span. The complement has no minimal generators in degrees at most \(S-k\), hence vanishes there by induction from its bottom degree.

If \(S=T\), the complementary degrees exceed \(T-k\), so the norm is zero on the complement. The free Hilbert series is obtained by multiplying its generator series by \((1+u)^k\). Comparing in degrees at most \(T-k\) proves the coefficient formula.
\end{proof}

\section{Ordinary and primitive top-homology tensors}
\begin{lemma}[Filtered lifting]\label{lem:filter}
For compatibly graded factors (each \(x_i\) has degree one), the ordinary group tensor module has a descending total-degree filtration, with associated graded equal to the primitive tensor module. Every graded free summand of that associated graded lifts to a free summand of the ordinary module.
\end{lemma}
\begin{proof}
The lowest homogeneous part of \(T_i\) is \(L_i\); higher terms raise degree by at least two. Lift the homogeneous free generators of the associated graded and use the operators \(T_i\) to define a filtered map from appropriately shifted free copies. Its associated graded map is the given injective free-span map. The filtered map is therefore injective and strict; it splits by Frobenius self-injectivity. The induced quotient filtration has associated graded the chosen primitive complement.
\end{proof}
\begin{theorem}[Exact top-homology tensor formula]\label{thm:top}
Let \(M_v\) be nonnegatively graded finite modules supported at degrees at most \(T_v\), whose geometric rank-one homology is concentrated at degree \(T_v\). Write \(P_v(u)=H_{M_v}(u)\), \(P=\prod_v P_v\), \(T=\sum_v T_v\). Both tensor structures have the same core dimension,
\[
 \boxed{\ c= P(1)-2^k[u^{T-k}]\frac{P(u)}{(1-u)(1+u)^k}.\ }\tag{3.1}
\]
A coefficient at a negative degree is zero. Empty products have core one, and a zero factor has core zero.
\end{theorem}
\begin{proof}
For a primitive rank-one operator the tensor is the total complex of the factor rank-one complexes; over a field the Künneth formula concentrates homology at \(T\). Theorem~\ref{thm:bgg} gives the free generator multiplicities through \(T-k\). Their sum is the coefficient in (3.1). By Lemma~\ref{lem:filter} these free copies lift in the ordinary tensor. The remaining filtered quotient has associated graded supported in \((T-k,T]\), and the ordinary norm raises filtration degree by \(k\), so vanishes. Lemma~\ref{lem:norm} proves exact equality.
\end{proof}

\section{Truncated radical tensor sequences}
Put \(R_t=A/J^{t+1}\), \(0\le t\le k\), with Hilbert series \(P_t(u)=\sum_{j=0}^t\binom{k}{j}u^j\). A coordinate change takes any nonzero \(\lambda\) to \(x_1\), and preserves the truncation. For multiplication by \(x_1\), monomials not involving \(x_1\) of degree less than \(t\) pair with their products by \(x_1\); the remaining monomials of degree \(t\) without \(x_1\) form homology. Thus \(R_t\) satisfies Theorem~\ref{thm:top} with homology dimension \(b_t=\binom{k-1}{t}\) and top degree \(t\) (the dimension is zero when \(t=k\)).
\begin{corollary}[Radical Tensor-Core Formula]
Every heterogeneous tensor product of the \(R_{t_v}\) has ordinary and primitive core dimension (3.1) with \(P=\prod_vP_{t_v}\), \(T=\sum_vt_v\). For \(1\le t\le k-1\) and \(nt\ge k\),
\[
 c_n(R_t)=b_t^n Q_{k,t}(n),
\]
where \(Q_{k,t}\) is a polynomial of degree \(k-1\) with leading coefficient
\[
 \frac{2^{k-1}}{(k-1)!}\left(\frac{t}{k-1}\right)^{k-1}.
\]
In particular \(\gamma(R_t)=b_t\). The cases \(t=0,k\) have respective invariants one and zero.
\end{corollary}
\begin{proof}
Only the asymptotic assertion needs proof. In (3.1) use the partial fractions
\[
 \frac{P_t(u)^n}{(1-u)(1+u)^k}
 =\frac{P_t(1)^n/2^k}{1-u}+\sum_{j=1}^k\frac{B_j(n)}{(1+u)^j}+D_n(u),
\]
where the polynomial part \(D_n\) has degree at most \(nt-k-1\). Set \(w=u+1\). Then
\[
 B_j(n)=[w^{k-j}]\frac{P_t(w-1)^n}{2-w}.
\]
The identities \(P_t(-1)=(-1)^t b_t\) and
\(P_t'(-1)/P_t(-1)=-kt/(k-1)\) follow by alternating binomial sums (for the derivative use \(j\binom{k}{j}=k\binom{k-1}{j-1}\)). Thus
\[
 \frac{B_j(n)}{((-1)^tb_t)^n}
 =\frac{(-kt/(k-1))^{k-j}}{2(k-j)!}n^{k-j}
 +O(n^{k-j-1}),
\]
with the left side a polynomial in \(n\). Extract at \(u^{nt-k}\): the first pole cancels \(P_t(1)^n\) in (3.1), and the contribution from pole \(j\) is\[-2^k B_j(n)(-1)^{nt-k}\binom{nt-k+j-1}{j-1}.\] All products are \(b_t^n\) times polynomials of degree at most \(k-1\). Their combined leading coefficient is
\[
 \frac{(-1)^{k+1}2^{k-1}}{(k-1)!}
 \left(t-\frac{kt}{k-1}\right)^{k-1},
\]
the stated positive number. The extreme modules are trivial and regular respectively, and the empty tensor has core one.
\end{proof}

\section{Equal-kernels and equal-images sequences}
Let \(M\) be a module of Loewy length at most two with the equal-kernels property (EKP): \(\ker\lambda=\soc M\) for every geometric nonzero \(\lambda\). Set \(a=\dim(M/\soc M)\), \(b=\dim\soc M\). A vector-space complement to the socle is degree zero and the socle degree one; all \(x_i\) raise degree. Each rank-one differential is injective from degree zero and its homology has dimension \(b-a\) at grade one. Zero top \(a=0\) is allowed.
\begin{theorem}[Equal-Kernels Tensor-Core Sequence]\label{thm:ekp}
Every heterogeneous product of such modules has exact core dimension (3.1), with \(P=\prod_v(a_v+b_vu)\), \(T\) equal to the number of factors. For repeated identical modules,
\[
 \boxed{\ c_n(M)=\sum_{j=0}^{\min(k-1,n)}(2a)^j\binom nj(b-a)^{n-j}.\ }\tag{5.1}
\]
Use \(0^0=1\). The same holds for the dual equal-images property (EIP) modules with their dual dimensions.
\end{theorem}
\begin{proof}
The heterogeneous assertion is Theorem~\ref{thm:top}. For the second let \(F_n\) denote the free rank. By (3.1),
\[
 F_n=[u^{n-k}]\frac{(a+bu)^n}{(1-u)(1+u)^k}.
\]
To compute its generating series, write \(n=i+h\) where \(i\) is the power of \(bu\); use \(\sum_{i\ge0}\binom{i+h}{h}(by)^i=(1-by)^{-h-1}\). With \(q=ay/(1-by)\) this gives
\[
 \sum_{n\ge0}F_ny^n
 =\frac{q^k}{(1-by)(1-q)(1+q)^k}
 =\frac{(ay)^k}{(1-(a+b)y)(1-(b-a)y)^k}.
\]
Consequently the core generating series is
\[
 \frac{1}{1-(a+b)y}-2^k\sum F_ny^n
 =\sum_{j=0}^{k-1}\frac{(2ay)^j}{(1-(b-a)y)^{j+1}},
\]
by a finite geometric sum. Extracting coefficients proves (5.1). Duality commutes with group tensor products and preserves free summands; the primitive action has the same property. This proves EIP by duality.
\end{proof}
For \(b>a\), equation (5.1) yields \(\gamma=b-a\), with leading polynomial factor, for \(a>0\),\[\frac{1}{(k-1)!}\left(\frac{2a}{b-a}\right)^{k-1}n^{k-1}.\] If \(k\ge2\) and \(a>0\), the case \(b=a\) cannot occur: the determinant of the square map from top to socle is a homogeneous polynomial of positive degree and must vanish somewhere on \(\PP^{k-1}\). For \(k=1\), equal dimensions give a free module. For \(a=0\), all action is trivial and the formula remains valid.

As a concrete generalized EKP family, consider the two consecutive layers \(I^l/I^{l+2}\) of the augmentation ideal \(I\) in the polynomial algebra \(\F[X_1,\ldots,X_k]\), where \(l\ge0\). The truncated layer is an \(A\)-module by multiplication by the variables: each square raises degree two and is zero. Its two dimensions are \(a=\binom{l+k-1}{k-1}\), \(b=\binom{l+k}{k-1}\), and every nonzero linear form injects the lower into the upper degree, by the domain property. This is the type of generalized module studied by Worch \cite{Worch}. Equation (5.1) gives its entire finite sequence, and \(\gamma=\binom{l+k-1}{k-2}\) for \(k\ge2\).

\section{Exact mixed cores from bundle cohomology}
We now allow homology in a single graded degree that is not necessarily the top. Assume that for each factor \(M_v\) this grade is \(S_v\), and the homology dimension is fixed over all geometric directions. Let \(\cF_v(S_v)\) be the homology bundle of \(C(M_v)\) at grade \(S_v\). Then \(\cF_v\) is the corresponding bundle with twist removed. Below, \(S=\sum S_v\), \(\cF=\bigotimes_v\cF_v\); all bundle cohomology is over \(\PP^{k-1}\).

\begin{theorem}[Mixed BGG Core Formula]\label{thm:mixed}
For the primitive tensor \(N\) of these factors, put \(h^q(t)=\dim H^q(\PP,\cF(t))\). Its core dimension equals
\[
 \boxed{\sum_{\ell=0}^{2k-2}(-1)^\ell\sum_{q=0}^{k-1}
 h^q(-q-\ell-1)\!
 \sum_{t=0}^{\min(k,2k-2-q-\ell)}\binom kt.}\tag{6.1}
\]
An inner sum with negative upper bound is zero. In particular for \(k=2\) and \(\cF=\cO(d)\) the dimension equals \(1+2|d|\).
\end{theorem}
\begin{proof}
The complex of a primitive tensor is the total tensor of the BGG complexes. Constant ranks make its homology the bundle tensor concentrated at \(S\), with bundle \(\cF(S)\). Let \(Q\) be its graded projective-free core. From Theorem~\ref{thm:bgg}, its grades below \(S-k+1\) vanish. Apply the same theorem to the dual complex, graded by negatives of the original degrees; homology is concentrated at \(-S\). Hence \(Q\) is supported on \([S-k+1,S+k-1]\).

For any grade \(j\), apply the spectral sequence proof of Theorem~\ref{thm:bgg}, twisted by \(\cO(-j-k)\), to \(Q\). The outgoing edge differential on \(Q_j/JQ_{j-1}\) is the norm, which vanishes. No lower-row term can have total degree \(j+k-1\), because its first allowed column is \(j+k\). The upper-row edge therefore equals the hypercohomology in that degree:
\[
 \dim Q_j/JQ_{j-1}=h^{j+k-1-S}(S-j-k).
\]
Here cohomology outside \([0,k-1]\) is zero.

Take a minimal graded free resolution of \(Q\). The \(\ell\)-th syzygy is projective-free: any free summand therein would split inside the previous free cover, contradicting containment in its radical. From the BGG short exact sequence of complexes for each cover, the new homology bundle occurs one grade higher, with unchanged twisted bundle \(\cF(S)\). Thus the number \(\beta_{\ell,j}\) of minimal free generators of the \(\ell\)-th syzygy at grade \(j\) equals
\[
 h^{j+k-1-S-\ell}(S-j-k).
\]
In particular \(H_Q(u)=(1+u)^k\sum_{\ell,j}(-1)^\ell\beta_{\ell,j}u^j\); the coefficient computations are finite because the least syzygy grade increases with \(\ell\). Sum coefficients through \(S+k-1\) (the maximum possible support). Set \(q=j+k-1-S-\ell\), so \(j=S+q+\ell-k+1\). For a free generator at \(j\) its contribution through the cutoff is \(\sum_{0\le t\le\min(k,2k-2-q-\ell)}\binom kt\), and the bundle twist is \(-q-\ell-1\). This proves (6.1). For \(k=1\), homology itself gives the same formula, without the spectral sequence. For \(k=2\) substitute
\[
 4h^0(-1)+3h^1(-2)-3h^0(-2)-h^1(-3)+h^0(-3).
\]
The identities \(h^0(\cO(m))=\max(m+1,0)\) and \(h^1(\cO(m))=\max(-m-1,0)\) give \(1+2|d|\) for a line bundle. In rank two this agrees with the classical dimensions of syzygies of the trivial module for the Klein four group, \(\dim\Omega^d\F=1+2|d|\), and their stable tensor law \(\core(\Omega^a\F\otimes\Omega^b\F)\cong\Omega^{a+b}\F\) (see \cite[Section 2]{BS}); this rank-two formula is not a new tensor decomposition.
\end{proof}

\section{Parity conjugacy and mixed ordinary tensors}
Call a module color-parity graded if it has a \((\mathbb Z/2)^k\)-grading for which \(x_i\) shifts the \(i\)-th parity and fixes the other parities.
\begin{theorem}[Parity Conjugacy]\label{thm:parity}
For any finite list of color-parity graded modules, the primitive and ordinary tensor modules are isomorphic as \(A\)-modules. No natural equivalence of the two Hopf structures is asserted.
\end{theorem}
\begin{proof}
Let \(P_{iv}\) be projection to odd \(i\)-parity in slot \(v\), and write \(x_{iv}\) for \(x_i\) there. For \(w<v\), the operator \(U_{iwv}=1+x_{iw}P_{iv}\) is an involution since \(x_{iw}^2=0\). The identity \(P_{iv}x_{iv}+x_{iv}P_{iv}=x_{iv}\), and commutation with all other \(x_{ja}\), show that conjugation sends \(x_{iv}\) to \(x_{iv}(1+x_{iw})\) and fixes every other generator. Compose these conjugations for each \(i\), in order of increasing \(v\). The previously formed products are fixed by later conjugations; within a fixed \(v\), the factors accumulate. The resulting conjugation sends
\[
 L_i\longmapsto\sum_v x_{iv}\prod_{w<v}(1+x_{iw})
 =\prod_v(1+x_{iv})-1=T_i.
\]
This gives the module isomorphism.
\end{proof}
The radical truncations, polynomial layers above and their duals all have color-parity gradings inherited from monomial exponents. Let \(\mathcal Q\) be the universal quotient bundle on \(\PP^{k-1}\), given by \(0\to\cO(-1)\to\F^k\otimes\cO\to\mathcal Q\to0\). For \(R_t\) the untwisted homology bundle is \(\bigwedge^t\mathcal Q\): at each line the top homology is the degree-\(t\) exterior quotient by that line. For the polynomial layers \(I^l/I^{l+2}\) it is \(\operatorname{Sym}^{l+1}\mathcal Q\), by the same quotient argument in the polynomial algebra. Duals give dual bundles.
\begin{corollary}[Exact Mixed Ordinary Cores]
For arbitrary finite tensor lists of these radical truncations, polynomial layers and their duals, (6.1) computes the ordinary core, using the tensor product of the indicated bundles and their duals. A projective factor yields zero. For \(k=2\), nonprojective factors contribute line bundles and the core dimension is \(1+2|d|\), where \(d\) is their signed degree sum.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:parity} and Theorem~\ref{thm:mixed}. When \(k=2\), \(\mathcal Q\cong\cO(1)\) by the determinant of its defining sequence.
\end{proof}
Even without color-parity, for \(k=2\) compatibly graded factors with single homology grades have ordinary and primitive cores of identical dimension. Indeed, lift the primitive free summand via Lemma~\ref{lem:filter}; the associated graded quotient has width at most \(2k-2=2\). Since its primitive norm vanishes, the ordinary norm raises filtration degree by at least \(k+1=3\), hence is zero. For ranks \(k\ge3\) no such equality for arbitrary graded factors follows just from this degree argument.

\section{Polynomial-exponential bounds for constant Jordan type}
Ungraded modules can be treated by a periodic BGG complex. Let \(M\) have geometric CJT of stable dimension \(R\). The locally free sheaf
\(\cF_1(M)=\ker D/\im D(-1)\), where \(D=\sum X_i x_i:M\otimes\cO\to M\otimes\cO(1)\), has rank \(R\). This is the standard stable Jordan-type bundle \cite{CFP,BP}.
\begin{lemma}[Periodic BGG norm bound]\label{lem:periodic}
If \(Q=\core(M)\), then
\[
 \dim Q\le 2^k\sum_{q=0}^{k-1}h^q(\PP,\cF_1(M)(-1-q)).
\]
\end{lemma}
\begin{proof}
For \(k=1\) this is immediate. Otherwise use the periodic complex \(C^i=Q\otimes\cO(i)\), indexed by all integers, twisted by \(\cO(-k)\). The two line-bundle cohomology rows are separated exactly as in the proof of Theorem~\ref{thm:bgg} with \(j=0\). The upper edge \(Q/JQ\) survives, since its norm differential is zero, and it is the only term of total degree \(k-1\). This spectral sequence converges: compute with a finite standard affine Čech cover (only degrees zero through \(k-1\)), so in every total degree the sum is finite. Taking complex cohomology first gives \(\cF_1(Q)(i-k)\) in column \(i\); the total \(k-1\) terms then bound the dimension of hypercohomology by \(\sum_{q=0}^{k-1} h^q(\cF_1(Q)(-1-q))\). Free modules have zero stable homology and their removal does not change the bundle. By Nakayama a free cover of rank \(\dim Q/JQ\) surjects onto \(Q\), proving the estimate.
\end{proof}
\begin{lemma}[Uniform bundle bound]\label{lem:coh}
Let \(\cF\) be a vector bundle of positive rank \(R\) on \(\PP^d\). For every fixed \(B>0\), uniformly for integer twists \(|t|\le B(n+1)\) and all \(q\),
\[
 h^q(\PP^d,\cF^{\otimes n}(t))=O((n+1)^d R^n).
\]
\end{lemma}
\begin{proof}
Choose an integer \(C\ge1\) larger than the Castelnuovo--Mumford regularities of \(\cF,\cF^*\). Regularity subadditivity for vector bundles on projective space \cite{Laz} gives \(\reg E_n,\reg E_n^*\le Cn\), \(E_n=\cF^{\otimes n}\). Since \(E_n^*(Cn)\) is globally generated, pick \(R^n\) sections spanning generically. The resulting map \(E_n\hookrightarrow\cO(Cn)^{R^n}\) is injective as a map of sheaves, since its kernel has rank zero and the source is torsion-free. Thus the bound holds for \(q=0\), uniformly for twists of absolute value at most any fixed multiple of \(n+1\).

For higher cohomology, restrict to a hyperplane, on which the same regularity bounds hold. For \(d=0\) the result is immediate. Induct on \(d\). The exact restriction sequence shows that \(h^q(E_n(t))\) is bounded by \(h^q(E_n(t+1))+h^{q-1}(E_n|_H(t+1))\). Telescope from \(t\) to a twist above the regularity threshold where higher cohomology vanishes. There are \(O(n+1)\) steps, each estimated by the induction hypothesis with twists of absolute value \(O(n+1)\). This proves the claimed bound.
\end{proof}
\begin{theorem}[Constant Jordan Type Growth]\label{thm:gamma}
For every finite geometric-CJT module in characteristic two,
\[
 R^n\le c_n^{\rm prim}(M)\le C_M(n+1)^{k-1}R^n
 \quad(n\ge1),\qquad \gamma_{\rm prim}(M)=R.
\]
When \(M\) is compatibly graded, the same inequalities and invariant hold for ordinary tensor powers. The case \(R=0\) means that the module is free.
\end{theorem}
\begin{proof}
For primitive tensors, the rank-one complex is a tensor of square-zero differentials. Locally on affine charts the constant-rank complexes split into contractible pairs and homology representatives. Their tensor has homology the tensor of the homology modules; the canonical product on homology glues across charts. Hence \(\cF_1(M^{\otimes n})\cong\cF_1(M)^{\otimes n}\). Lemmas~\ref{lem:periodic} and \ref{lem:coh} prove the upper bound. Restricting to any primitive rank-one line gives stable dimension exactly \(R^n\); a free \(A\)-module restricts freely (change coordinates so the line is \(x_1\)). This yields the lower bound. If \(R=0\), the periodic norm bound forces core zero.

For a compatible grading, filtered lifting gives \(c_n^{\rm ord}\le c_n^{\rm prim}\). Restriction to an actual cyclic subgroup generated by \(g_1\) is monoidal for ordinary tensor and has homology dimension \(R\). The stable part over this cyclic subgroup consists of \(R\) trivial summands, so the restriction of the tensor has stable dimension \(R^n\); removing free \(A\)-summands preserves it. This proves the lower bound. Taking \(n\)-th roots proves both limits.
\end{proof}
In these classes, if two modules have ranks \(R_1,R_2\), the tensor invariant is \(R_1R_2\): the cyclic lower bound gives one inequality and submultiplicativity of core dimensions of tensor powers gives the other. In particular tensoring with the dual squares the invariant in the indicated classes. The argument does not give the ordinary ungraded case simply by passing to the primitive coproduct.

\section{Computational controls and disclosure}
Two exact JavaScript control suites in the accompanying reproducibility archive test truncated radical powers, two-layer equal-kernels modules, heterogeneous products, mixed cores, parity conjugacies, rank-two formulas and the weighted branching identity. All controls are finite corroborations; the universal statements above use the proofs, not extrapolation. The reproducibility README records the exact commands and verification outputs. Sections~1--8 do not depend on either preprint used in the conditional appendix. This work was AI-assisted and has not undergone independent human peer review. No claim of priority is made. Remaining questions include mixed exact ordinary cores without color-parity in ranks at least three, and multiple homology grades (where extension data may intervene).

\appendix
\section{Conditional comparison with the ordinary species formula}\label{app:conditional}
This appendix is not among the independent results of the article. Its calculation is conditional on Coulembier--Flake's preprint \cite[Theorem 3.21]{CF} and Wong's preprint \cite[Theorem 1.5]{Wong}. We have not independently verified their general theorems (in particular, the species-maximization argument in Wong). The following implication is provided only for comparison, not as a proof of an unrestricted ordinary-tensor conjecture.

\begin{remark}[Conditional CJT sine specialization of Wong's formula]\label{thm:sine}
Let \(G\) be a finite group, \(\F\) algebraically closed of characteristic \(p>0\), with \(p\mid |G|\). Suppose the ordinary \(\F G\)-module \(M\) has constant geometric Jordan type \(\sum_{j=1}^p b_j[j]\) at every geometric \(\pi\)-point. Assuming the cited lifting theorem and the species formula of \cite{Wong},
\[
 \gamma_G(M)=\sum_{j=1}^{p-1}b_j\frac{\sin(j\pi/p)}{\sin(\pi/p)}.
\]
For \(p=2\) this is the stable dimension \(b_1\), including ungraded modules. If \(p\nmid|G|\), all modules are projective and the invariant is zero.
\end{remark}
\begin{proof}[Conditional calculation]
Write \(s_j=\sin(j\pi/p)/\sin(\pi/p)\). Fix an elementary abelian subgroup \(E\) of rank \(r\) and an embedding \(\iota:E\hookrightarrow(\F,+)\). Set \(q=p^r\), \(m=p^{r-1}\), \(X=M|_E\), and write \(\mathrm{St}_{r-1}=L(m-1)\) for the corresponding \(SL_2\) Steinberg module. Here \(L(a)\) denotes the simple \(SL_2\)-module of highest weight \(a\). The algebra isomorphism of Coulembier--Flake \cite[Lemma 3.19]{CF} identifies \(\F E\) with
\[
 A_r=\F[z_0,\ldots,z_{r-1}]/(z_0^p,\ldots,z_{r-1}^p).
\]
Put \(c_i=\phi^{-1}(z_i)\), where \(\phi\) denotes that isomorphism. The multiplicity space \(B_j(d)\) for a \(p\)-nilpotent operator \(d\) consists of one dimension per Jordan block of size \(j\); the other commuting operators act on its canonical subquotient. For the base-\(p\) digits \(a=\sum_{i=0}^{r-1}a_ip^i\), let
\[
 H_X(a)=B_{a_0+1}(c_0)\cdots B_{a_{r-1}+1}(c_{r-1})(X),
\]
with the rightmost functor applied first, as in \cite[Definition 3.20]{CF}. By \cite[Theorem 3.21]{CF}, the sum of \(\mathrm{St}_{r-1}\otimes L(a)\) with multiplicities \(\dim H_X(a)\) is a tilting lift of \(\mathrm{St}_{r-1}\otimes X\) from \(E\) to \(SL_2\).

Following \cite[Definition 1.2]{Wong}, apply \(F_q(U)=(\operatorname{ch}U)(e^{\pi\mathrm{i}/q})\) to this lift and divide by \(F_q(\mathrm{St}_{r-1})=\sin(m\pi/q)/\sin(\pi/q)>0\). Additivity and multiplicativity cancel the common Steinberg factor. Steinberg's tensor product theorem gives \(L(a)=\bigotimes_{i=0}^{r-1} L(a_i)^{(i)}\), where the superscript denotes Frobenius twist. The restricted simple \(L(a_i)\), with \(0\le a_i<p\), has weights \(a_i,a_i-2,\ldots,-a_i\), multiplied by \(p^i\) under the twist. Summing this weight character at \(e^{\pi\mathrm{i}/q}\) yields
\[
 \kappa_\iota(X)=\sum_{0\le a<q}\dim H_X(a)
 \prod_{i=0}^{r-1}
 \frac{\sin((a_i+1)\pi/p^{r-i})}{\sin(\pi/p^{r-i})}.
\]
In particular the first-applied functor has weight \(s_j\) with \(j=a_{r-1}+1\). The map \(\F[t]/(t^p)\to\F E\) defined by \(t\mapsto c_{r-1}\) is a \(\pi\)-point: it is flat, since the isomorphism \(\phi\) makes \(A_r\) free over its truncated-polynomial subalgebra in \(z_{r-1}\), and it factors through the commutative unipotent elementary abelian subgroup algebra. The composite into \(\F G\) remains flat by freeness over \(\F E\). Thus geometric CJT really does apply to this first block decomposition, giving \(\dim B_j(c_{r-1})(X)=b_j\).

Every other weight, with denominator angle \(\pi/p^h\) for \(h\ge2\), is nonnegative and at most \(a_i+1\): use the triangle inequality for the finite sum of unit complex phases defining the restricted character. At each subsequent level the identity
\[
 \dim V=\sum_{j=1}^p j\dim B_j(d)(V)
\]
bounds the sum of nonnegative weighted branches by the input dimension. Summing from the last level back to the first, and using \(s_p=0\), shows that every species is at most \(\sum_{j<p}s_j b_j\). Wong's Theorem 1.5 takes their maximum, giving the upper bound. Rank-one \(E\) (an actual cyclic subgroup of order \(p\)) has no lower digits, so its species equals the desired sine-weighted sum, which supplies the reverse bound. Maschke's theorem gives the semisimple case.
\end{proof}
On their overlapping hypotheses the conditional specialization and Theorem~\ref{thm:gamma} agree in characteristic two. Their proof dependencies differ: the BGG argument is independent of the cited species formula and yields explicit polynomial bounds and finite sequences; the general ordinary sine formula uses the external result. Wong already states the full dual-product identity \(\gamma_G(M\otimes M^*)=\gamma_G(M)^2\) in \cite[Theorem 2.1]{Wong}. We claim neither a new proof of that conjecture nor independent validation of the whole external species theorem.


\begin{thebibliography}{99}
\bibitem{BC} D.~J. Benson and J.~F. Carlson, Nilpotence and generation in the stable module category, \emph{J. Pure Appl. Algebra}, \href{https://doi.org/10.1016/j.jpaa.2018.01.001}{doi:10.1016/j.jpaa.2018.01.001}.
\bibitem{BS} D. Benson and P. Symonds, The non-projective part of the tensor powers of a module, \emph{J. London Math. Soc.}, \href{https://doi.org/10.1112/jlms.12288}{doi:10.1112/jlms.12288}; \href{https://arxiv.org/abs/1902.02895}{arXiv:1902.02895}.
\bibitem{CFP} J. Carlson, E. Friedlander and J. Pevtsova, Modules of constant Jordan type, \href{https://arxiv.org/abs/0707.3845}{arXiv:0707.3845}.
\bibitem{BP} D. Benson and J. Pevtsova, A realization theorem for modules of constant Jordan type and vector bundles, \href{https://arxiv.org/abs/1007.3827}{arXiv:1007.3827}.
\bibitem{EFS} D. Eisenbud, G. Fl\o ystad and F.-O. Schreyer, Sheaf cohomology and free resolutions over exterior algebras, \href{https://arxiv.org/abs/math/0104203}{arXiv:math/0104203}.
\bibitem{Worch} J. Worch, Categories of modules for elementary abelian $p$-groups and generalized Beilinson algebras, \href{https://arxiv.org/abs/1206.1556}{arXiv:1206.1556}.
\bibitem{Laz} R. Lazarsfeld, \emph{Positivity in Algebraic Geometry I}, Springer, 2004, Proposition 1.8.9.
\bibitem{CF} K. Coulembier and J. Flake, The Benson--Etingof--Ostrik conjecture for finite tensor categories, \href{https://arxiv.org/abs/2610.04096v3}{arXiv:2610.04096v3}, Theorem 3.21.
\bibitem{Wong} S. L. Wong, An explicit species formula for the gamma invariant, \href{https://hexagonmath.org/pdf/2612.01371v1}{Hexagon 2612.01371v1}, Theorem 1.5.
\end{thebibliography}
\end{document}